\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb{Z}}\newcommand{\Q}{\mathbb{Q}}\newcommand{\R}{\mathbb{R}}\newcommand{\F}{\mathbb{F}}\newcommand{\bO}{\mathbb{O}}
\newcommand{\Zp}{\Z[\varphi]}\newcommand{\I}{\mathbb{I}}\newcommand{\G}{G_0}
\newcommand{\Cox}{\mathcal{C}}
\newcommand{\s}{\sqrt5}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\re}{Re}\DeclareMathOperator{\tr}{tr}
\title[Two golden orders]{Two golden orders:\\ the icosians, their double, and twelve copies of $E_8$}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
The icosians $\I$ are a maximal order in the quaternions over $\Q(\sqrt5)$, whose $120$ units are the vertices of the $600$-cell. Their double $\G=\I\oplus\I\ell$ is an order in the octonions. We compare the two orders through their rational lattices, their units and their multiplication. With the trace of the norm the icosians are an even lattice of determinant $625$, and not the lattice $E_8$. We show that between this lattice and its dual there are exactly twelve unimodular lattices, all isometric to $E_8$: six are stable under the multiplication by the icosians on the left, six on the right, and the two families are the left and the right ideals of the matrix algebra $M_2(\F_5)$. Each of them is the classical icosian model of $E_8$, moved by the multiplication by an icosian of norm $2+\varphi$. For the double the same construction gives $39312$ even unimodular lattices of rank $16$, and none of them is stable under the multiplication of $\G$, not even on one side. The reason is that the quotient is now the split octonion algebra over $\F_5$, whose left multiplications generate all the $8\times8$ matrices. We then determine the associators of the $240$ units of $\G$. Seven of the eight classes of triples have the same distribution, that of the traces of the commutators in the binary icosahedral group, and exactly $61/320$ of all the triples associate. Finally, we show that the determinant $625$ does not affect the diffraction of the quasicrystals obtained from the icosians.
\end{abstract}
\maketitle

\section{Introduction and motivations}
The integers have a beautiful extension in each of the division algebras. The Gaussian and the Eisenstein integers live in the complex numbers, the Hurwitz integers in the quaternions, and the integral octonions of Coxeter \cite{Cox} in the octonions. In the last two cases the units are the roots of $D_4$ and of $E_8$, two root systems that belong to the world of crystals. If the coefficients are taken in the ring $\Zp$ of the golden ratio, with $\varphi^2=\varphi+1$, a new example appears in dimension four. It is the ring of the icosians $\I$, whose units are the $120$ elements of the binary icosahedral group $2I$, and also the $120$ vertices of the $600$-cell and the roots of $H_4$, a symmetry that no crystal can have.

The icosians are famous for their link with the lattice $E_8$, which appears when the coefficients in $\Zp$ are read as pairs of integers \cite{CSl,Ti80,MP}. One often says that ``the icosians are $E_8$''. This sentence needs some care, since it depends on the way in which an element of $\Zp$ is turned into a rational number. The most natural way is the trace, and with the trace the icosians are \emph{not} $E_8$: they are a lattice of determinant $625$. In this work we ask how far this lattice is from $E_8$, and what happens when the icosians are replaced by their Cayley--Dickson double
\begin{equation}\label{eq:G0}
\G=\I\oplus\I\ell,\qquad (a+b\ell)(c+d\ell)=(ac-\overline d\,b)+(da+b\,\overline c)\ell,
\end{equation}
which is the simplest octonionic order over $\Zp$ and was considered in \cite{Cor15}.

The two orders look very similar. Both have a unimodular norm over $\Zp$, both are maximal, and the lattice of the second is just twice the lattice of the first. Nevertheless they behave in opposite ways, as Table~\ref{tab:syn} shows.

\begin{table}[h]
\centering\small
\begin{tabular}{lll}
\toprule
 & icosians $\I$ & double $\G$\\\midrule
algebra & quaternions, associative & octonions, not associative\\
norm-one units & $120$, roots of $H_4$ & $240$, roots of $H_4\oplus H_4$\\
trace lattice & rank $8$, determinant $5^4$ & rank $16$, determinant $5^8$\\
discriminant quotient & $M_2(\F_5)$ & split octonions over $\F_5$\\
unimodular lattices above it & $12$, all $E_8$ & $39312$\\
of which stable on the left & $6$ & $0$\\
of which stable on the right & $6$ & $0$\\
associating triples of units & all & $61/320$\\
\bottomrule
\end{tabular}
\vspace{2mm}
\caption{\emph{Synoptic table of the two golden orders. ``Stable'' means stable under the multiplication by the elements of the order, and the unimodular lattices are the even ones that lie between the trace lattice and its dual.}}\label{tab:syn}
\end{table}

\begin{thm}\label{thm:main}
Let $L$ be the lattice of the icosians with the quadratic form $Q(x)=\Tr N(x)$, where $\Tr$ is the trace of $\Q(\s)$ over $\Q$, let $L^\#$ be its dual lattice, and let $M$, $M^\#$ be the corresponding lattices of $\G$.
\begin{enumerate}
\item There are exactly twelve unimodular lattices between $L$ and $L^\#$. They are all isometric to $E_8$. Six of them are stable under left multiplication by $\I$ and are of the form $\frac1{\s}\,\I\pi$, six are stable under right multiplication and are of the form $\frac1{\s}\,\pi\,\I$, where $\pi$ is an icosian of norm $\s\varphi=2+\varphi$. No one is stable on both sides.
\item There are exactly $39312$ even unimodular lattices between $M$ and $M^\#$, and none of them is stable under left multiplication by $\G$, or under right multiplication.
\item Of the $240^3$ triples of norm-one units of $\G$, exactly $2\,635\,200$ associate, that is a fraction $61/320$.
\end{enumerate}
\end{thm}

The structure of the paper is the following. In Sec.~\ref{sec:gold} we recall the arithmetic of the golden ring and explain why it is natural among the symmetries which are not crystallographic. In Sec.~\ref{sec:ico} we study the lattice of the icosians, we count the icosians of given norm and we prove the first part of Theorem~\ref{thm:main}. In Sec.~\ref{sec:double} we pass to the double and prove the second part. In Sec.~\ref{sec:ass} we determine the associators and compare $\G$ with the other golden order, the one that comes from the integral octonions of Coxeter. In Sec.~\ref{sec:quasi} we discuss a consequence for quasicrystals. In Sec.~\ref{sec:check} we describe the checks made with the computer and in Sec.~\ref{sec:conc} we draw our conclusions.

\section{The golden ring}\label{sec:gold}
Finite groups generated by reflections are divided into those that preserve a lattice, the crystallographic ones, and the others. For the second ones the natural coefficients are not the integers. A simple invariant measures how far they are from being crystallographic, i.e., the field generated by the traces of their elements.

\begin{prop}\label{prop:quad}
The irreducible finite reflection groups whose traces generate a quadratic field are $H_3$, $H_4$ and the dihedral groups $I_2(5)$, $I_2(8)$, $I_2(10)$, $I_2(12)$. The field is $\Q(\s)$ for $H_3$, $H_4$, $I_2(5)$ and $I_2(10)$, it is $\Q(\sqrt2)$ for $I_2(8)$ and $\Q(\sqrt3)$ for $I_2(12)$.
\end{prop}
\begin{proof}
In rank at least three the only irreducible groups which are not crystallographic are $H_3$ and $H_4$ \cite{Hum}. They contain a product of two reflections of order $5$, and their matrices can be written over $\Q(\s)$. In rank two the group $I_2(m)$ contains reflections, of trace $0$, and rotations of angle $2\pi k/m$, of trace $2\cos(2\pi k/m)$. These numbers generate the real subfield of the $m$-th cyclotomic field, which has degree $\phi(m)/2$ for $m\geq3$, and $\phi(m)=4$ exactly for $m=5,8,10,12$.
\end{proof}

The four numbers $5$, $8$, $10$ and $12$ are the orders of rotation of the planar quasicrystals which have been observed most frequently \cite{BG}. The golden field is the only one of the three that continues in dimension three and four.

Every element of $\Zp$ has the form $a+b\varphi$ with $a,b\in\Z$. We denote by $\alpha\mapsto\alpha'$ the conjugation, which sends $\varphi$ to $1-\varphi$, and we recall that
\begin{equation}\label{eq:norm}
\Tr(a+b\varphi)=2a+b,\qquad \alpha\alpha'=a^2+ab-b^2,\qquad \s=2\varphi-1.
\end{equation}
The units are $\pm\varphi^n$. The ring is Euclidean for the absolute value of $\alpha\alpha'$. Indeed, for $x,y\in\Zp$ with $y\neq0$ we can choose $q$ so that $x/y-q=a+b\varphi$ with $|a|,|b|\leq\frac12$, and on this square one has
\begin{equation}\label{eq:eucl}
|a^2+ab-b^2|\leq\tfrac5{16},
\end{equation}
since the maximum is attained for $a=\pm\frac12$, $b=\pm\frac14$ with equal signs, or for $a=\pm\frac14$, $b=\pm\frac12$ with opposite signs. Hence all the ideals are principal. The prime $5$ is ramified, since $5=(\s)^2$, and the quotient of $\Zp$ by $\s$ is $\F_5$, with $\varphi\mapsto3$. As we will see, this is the only prime that matters here.

An element is totally positive if $\alpha>0$ and $\alpha'>0$, and we write $\alpha\gg0$. If $\alpha$ is totally positive then $\Tr\alpha\geq2\sqrt{\alpha\alpha'}\geq2$, and the trace is $2$ only for $\alpha=1$. We shall use this remark several times.

\section{The icosians and twelve copies of \texorpdfstring{$E_8$}{E8}}\label{sec:ico}
We now recall the quaternionic order. Let $\I$ be the $\Zp$-module generated by
\begin{equation}\label{eq:basis}
1,\qquad i,\qquad h=\tfrac12(1+i+j+k),\qquad g=\tfrac12\bigl(-1+(\varphi-1)i-\varphi j\bigr).
\end{equation}
It is a maximal order in the quaternions over $\Q(\s)$, the ring of the icosians, and its elements of norm $1$ form the group $2I$ of order $120$ \cite{Vo,CSl}. Let $N(x)=x\overline x$ be the norm and $B(x,y)=N(x+y)-N(x)-N(y)=2\re(x\overline y)$ its polar form. In the basis \eqref{eq:basis} we have
\begin{equation}\label{eq:gram}
B=\begin{pmatrix}2&0&1&-1\\0&2&1&\varphi-1\\1&1&2&-1\\-1&\varphi-1&-1&2\end{pmatrix},\qquad \det B=\varphi^2.
\end{equation}
The determinant is a unit, thus $B$ is unimodular over $\Zp$. In order to have a lattice over $\Z$ one needs a linear map from $\Zp$ to $\Z$. Every such map is $\alpha\mapsto\Tr(\lambda\alpha)$, where $\lambda$ belongs to the inverse different $\frac1{\s}\Zp$, and two choices are of special interest,
\begin{equation}\label{eq:two}
T(x,y)=\Tr B(x,y),\qquad E(x,y)=\Tr\Bigl(\tfrac{\varphi}{\s}\,B(x,y)\Bigr).
\end{equation}
Both are positive definite, since $\varphi/\s$ is totally positive. On $\alpha=a+b\varphi$ the first map is $2a+b$ and the second is $a+b$.

\begin{prop}\label{prop:forms}
The lattice $L=(\I,T)$ is even, of determinant $625$, with $L^\#=\frac1{\s}L$ and $L^\#/L\simeq\F_5^4$. The lattice $(\I,E)$ is even and unimodular, hence it is isometric to $E_8$. Its $240$ roots are the units of $2I$ and their multiples by $\varphi^{-1}$.
\end{prop}
\begin{proof}
Both forms are even since $B(x,x)=2N(x)$. Let $\lambda$ be $1$ or $\varphi/\s$. An element $y$ satisfies $\Tr(\lambda B(x,y))\in\Z$ for all $x\in\I$ if and only if $\lambda B(x,y)\in\frac1{\s}\Zp$ for all $x$, because $\I$ is a $\Zp$-module. Since $B$ is unimodular, this means that $y\in\frac1{\lambda\s}\I$. For $\lambda=1$ the dual is $\frac1{\s}\I$ and the quotient is $\I/\s\I\simeq\F_5^4$. For $\lambda=\varphi/\s$ the dual is $\varphi^{-1}\I=\I$. An even unimodular lattice of rank $8$ is isometric to $E_8$ \cite{CSl}. Finally, $x$ is a root of $E$ if $N(x)=a+b\varphi$ with $a+b=1$. The totally positive elements of this form are $1$ and $2-\varphi=\varphi^{-2}$, which gives the last statement.
\end{proof}

Thus the same module gives two different lattices, and the difference lies only in the choice of $\lambda$. This is the precise meaning of the sentence quoted in the introduction. The relation between the two is nevertheless closer than one could expect.

\subsection*{How many icosians have a given norm}
Since all the one-sided ideals of $\I$ are principal \cite{Vo}, the number of elements of a given norm has a simple formula, which was found by Moody and Weiss \cite{MW}. If $\alpha\in\Zp$ is totally positive, then
\begin{equation}\label{eq:mw}
\#\{x\in\I:N(x)=\alpha\}=120\,\sigma(\alpha),\qquad \sigma(\alpha)=\sum_{(\delta)\mid(\alpha)}|\delta\delta'|,
\end{equation}
where the sum is over the ideals that divide $(\alpha)$. If we read \eqref{eq:mw} through the two maps of \eqref{eq:two}, we get two sequences of integers. With the first one the number of icosians with $\Tr N(x)=n$ is
\begin{equation}\label{eq:R}
\begin{array}{c|ccccccccc}
n&0&1&2&3&4&5&6&7&8\\\hline
\#&1&0&120&240&600&1440&2400&3120&5400
\end{array}
\end{equation}
With the second one we find the numbers of vectors of $E_8$, and therefore an identity between divisor sums over $\Zp$ and over $\Z$.

\begin{cor}\label{cor:sigma}
For every $m\geq1$ one has
\begin{equation}\label{eq:sigma}
\sum_{\substack{a+b=m\\ a+b\varphi\gg0}}\sigma(a+b\varphi)=2\sum_{d\mid m}d^3.
\end{equation}
\end{cor}
\begin{proof}
By Proposition~\ref{prop:forms} and \eqref{eq:mw} the left side multiplied by $120$ is the number of vectors of $E_8$ of norm $2m$, which is $240\sum_{d\mid m}d^3$ \cite{CSl}.
\end{proof}
\noindent For $m=1$ the left side is $\sigma(1)+\sigma(2-\varphi)=2$. For $m=2$ the five elements $2$, $1+\varphi$, $3-\varphi$, $4-2\varphi$ and $5-3\varphi$ give $5+1+6+5+1=18=2(1+8)$.

\subsection*{The unimodular lattices above the icosians}
We can now ask which unimodular lattices contain $L$. A unimodular lattice $U$ which contains $L$ is contained in $L^\#$, so that it corresponds to a subspace $U/L$ of $L^\#/L$. By Proposition~\ref{prop:forms} the map $x\mapsto x/\s$ identifies this quotient with $\I/\s\I$, which is a familiar object.

\begin{lem}\label{lem:m2}
The ring $\I/\s\I$ is isomorphic to $M_2(\F_5)$, the norm becomes the determinant, and $2I$ is mapped isomorphically onto $SL_2(\F_5)$. For $y=x/\s\in L^\#$ one has $T(y,y)/2\equiv\frac25\det(x)$ modulo $\Z$.
\end{lem}
\begin{proof}
The polar form of the norm is still nondegenerate modulo $\s$ by \eqref{eq:gram}, hence $\I/\s\I$ is a quaternion algebra over $\F_5$, and over a finite field this is the algebra of $2\times2$ matrices with the determinant. The kernel of $2I\to SL_2(\F_5)$ consists of units with $u\equiv1$ modulo $\s$. For $u\neq1$ we would have that $N(u-1)=2-\tr u$ is divisible by $5=(\s)^2$, but the values of $2-\tr u$ on $2I$ are $4,3,2,1$ and $2\pm\varphi$, $3-\varphi$, $1+\varphi$, and their norms over $\Z$ are never divisible by $25$. Both groups have order $120$. For the last statement, $\Tr N(y)=\Tr(N(x)/5)$, and $\Tr\alpha\equiv2\bar\alpha$ modulo $5$, where $\bar\alpha$ is the class of $\alpha$ in $\Zp/\s=\F_5$, because $\alpha\equiv\alpha'$ modulo $\s$.
\end{proof}

A first consequence is elementary. The form $Q=\Tr N$ on $L/5L$ depends only on the class of $x$ modulo $\s$, and it is $2\det$. In $M_2(\F_5)$ there are $145$ matrices with determinant $0$ and $120$ with any other given determinant, thus among the $5^8$ classes of $L$ modulo $5$ the value $0$ is taken $145\cdot625=90625$ times and each other value $120\cdot625=75000$ times. The second consequence is the first part of the main theorem.

\begin{thm}\label{thm:twelve}
There are exactly twelve unimodular lattices $U$ with $L\subset U\subset L^\#$, and they are all isometric to $E_8$. For six of them $\I U=U$, for the other six $U\I=U$, and no one has both properties. The first six are the lattices $\frac1{\s}\I\pi$ and the other six are $\frac1{\s}\pi\I$, where $\pi$ runs over the icosians of norm $2+\varphi$.
\end{thm}
\begin{proof}
A lattice $U$ between $L$ and $L^\#$ is unimodular if and only if $W=U/L$ equals its own orthogonal, that is, $W$ is a totally isotropic plane in $M_2(\F_5)$ with the determinant. Here the characteristic is odd, so that the values of $\det$ on $W$ vanish and $U$ is even by Lemma~\ref{lem:m2}. Therefore $U\simeq E_8$.

A plane of singular matrices in $M_2(\F_5)$ is of one of two kinds: either all its elements have the same kernel or all of them have the same image. Indeed, let $m,n$ be a basis of $W$ made of matrices of rank one, with different kernels and different images, and choose $v$ in the kernel of $m$ and $w$ in the kernel of $n$. Then $(m+n)v=nv$ and $(m+n)w=mw$ are independent, and $m+n$ is invertible, which is a contradiction. If two elements of $W$ have the same kernel and different images, a third element with a different kernel would have to share its image with both, hence the property extends to the whole plane. The matrices with a given kernel are a left ideal, those with a given image are a right ideal, and there are $|P^1(\F_5)|=6$ of each kind. A plane which is both a left and a right ideal does not exist since $M_2(\F_5)$ is simple.

Finally, a left ideal $W$ corresponds to a left ideal of $\I$ that contains $\s\I$ with index $25$. It is principal, equal to $\I\pi$, and $N(\pi)$ generates $(\s)$. Since $N(\pi)$ is totally positive and the totally positive units are the squares $\varphi^{2n}$, after the multiplication of $\pi$ by a power of $\varphi$ we can assume $N(\pi)=\s\varphi=2+\varphi$.
\end{proof}

For instance $\pi=1+\varphi i$ has norm $1+\varphi^2=2+\varphi$. By \eqref{eq:mw} there are $120\,(1+5)=720$ icosians of this norm, and since each left ideal has $120$ generators of this norm we find again the number six. Moreover, for $x\in\I$ we have
\begin{equation}\label{eq:link}
\Tr N\!\left(\frac{x\pi}{\s}\right)=\Tr\!\left(\frac{2+\varphi}{5}\,N(x)\right)=\Tr\!\left(\frac{\varphi}{\s}\,N(x)\right),
\end{equation}
so that the map $x\mapsto x\pi/\s$ is an isometry from $(\I,E)$ to one of the twelve lattices. In other words, the classical icosian model of $E_8$ and the trace lattice are related by the multiplication by an element of norm $2+\varphi$, divided by $\s$. All in all, the lattice of determinant $625$ is not $E_8$, but it is contained in twelve copies of it.

\begin{rem}\label{rem:axes}
The group $2I$ acts by conjugation on the six left ideals as $PSL_2(\F_5)\simeq A_5$ acts on the six points of $P^1(\F_5)$. This is also the action of the rotations of the icosahedron on its six axes of order five, therefore each copy of $E_8$ that is stable on the left can be labelled by a pair of opposite vertices of the icosahedron.
\end{rem}

\section{The double}\label{sec:double}
We now apply the same ideas to the octonionic order \eqref{eq:G0}. Its norm is $N(a+b\ell)=N(a)+N(b)$, thus its polar form is the sum of two copies of \eqref{eq:gram}, with determinant $\varphi^4$. We begin with the notion of an order that is larger than $\G$. The following fact was proved in \cite{Cor15}; the argument is short and we repeat it.

\begin{prop}\label{prop:max}
There is no $\Zp$-module $R$ in the octonions over $\Q(\s)$ which contains $\G$ strictly and on which the norm takes values in $\Zp$. In particular $\G$ is a maximal order. The same holds for $\I$ in the quaternions.
\end{prop}
\begin{proof}
Let $x\in R$ and $y\in\G$. Then $B(x,y)=N(x+y)-N(x)-N(y)$ belongs to $\Zp$. Since $B$ is unimodular on $\G$, we get $x\in\G$.
\end{proof}

In the literature on integral octonions the enlargement of a doubled order plays an important role. The double of the Hurwitz integers has units of type $D_4\oplus D_4$ and it can be enlarged to the order of Coxeter, whose units are of type $E_8$ \cite{CS}. Over $\Zp$ this step is not possible, since the double of the icosians is already unimodular. One could still hope to enlarge $\G$ if only the \emph{trace} of the norm is required to be an integer, and here there is room, because the lattice $M=(\G,T)$ has determinant $5^8$ and $M^\#/M\simeq\G/\s\G$.

\begin{thm}\label{thm:none}
There are exactly $39312$ even unimodular lattices $U$ with $M\subset U\subset M^\#$. If $U$ is any subgroup with $M\subset U\subset M^\#$ and $\G U\subset U$, or $U\G\subset U$, then $U=M$ or $U=M^\#$. In particular none of the $39312$ unimodular lattices is stable under the multiplication by $\G$ on one side.
\end{thm}
\begin{proof}
The quotient $\bO_5=\G/\s\G$ is an octonion algebra over $\F_5$ with nondegenerate norm, hence it is the split one \cite{SV}. As in Theorem~\ref{thm:twelve}, the even unimodular lattices correspond to the totally isotropic subspaces of dimension $4$ in a hyperbolic space of dimension $8$, whose number is $2\,(5+1)(5^2+1)(5^3+1)=39312$.

For the second statement we show that the left multiplications $L_a$, with $a\in\bO_5$, generate the algebra of all the endomorphisms of $\bO_5$, which has no invariant subspaces except $0$ and the whole space. If $a$ is orthogonal to $1$ then $a^2=-N(a)$, and the identity $a(ax)=a^2x$ gives $L_a^2=-N(a)$. Thus the $L_a$ define a representation of the Clifford algebra of a nondegenerate quadratic form in $7$ variables. The even part of this algebra is a central simple algebra of dimension $2^6=64$. Its image in the endomorphisms of $\bO_5$, which have dimension $64$ as well, is isomorphic to it, and therefore it is the whole algebra. The conjugation exchanges left and right multiplications, and the same holds for the right ones.
\end{proof}

The contrast with the icosians is clear. For them all the unimodular lattices are stable on one side, while for the double none is, although there are many more of them. In the associative case the left multiplications by the $4$-dimensional algebra $M_2(\F_5)$ form an algebra of dimension $4$, which leaves many subspaces invariant. In the octonionic case the left multiplications do not form an algebra, and the algebra that they generate is as large as possible. In \cite{Cor15} the absence of stable subspaces was found with an enumeration of the $19656$ isotropic lines of $\bO_5$, and for the multiplication on both sides. Theorem~\ref{thm:none} explains the result and shows that one side is enough.

\begin{rem}\label{rem:half}
If we ask for the multiplication by the icosians only, there are solutions. For a left ideal $\I\pi_1$ and a right ideal $\pi_2\I$ as in Theorem~\ref{thm:twelve}, the lattice $\frac1{\s}(\I\pi_1\oplus(\pi_2\I)\ell)$ is isometric to $E_8\oplus E_8$ and it is stable under the left multiplication by $\I$, because $a(b\ell)=(ba)\ell$. The second half of $\G$ is the one that exchanges the two components, and it destroys the stability.
\end{rem}

\section{The associators of the units}\label{sec:ass}
The trace lattice of $\G$ is the double of that of $\I$ and does not see the multiplication. In order to measure how much $\G$ differs from an associative ring, we consider its elements of norm one.

\begin{prop}\label{prop:units}
The elements of norm one in $\G$ are the $240$ elements of $2I\cup2I\,\ell$, i.e., the roots of $H_4\oplus H_4$.
\end{prop}
\begin{proof}
If $N(a)+N(b)=1$ with $a,b\neq0$, then the two summands are totally positive and their traces are at least $2$, while $\Tr1=2$.
\end{proof}

For three units we consider the associator $A(x,y,z)=(xy)z-x(yz)$ and its norm. We divide the triples into eight classes of $120^3$ elements, according to the halves that contain the three units. It turns out that all the associators can be written with commutators of icosians.

\begin{lem}\label{lem:comm}
Let $x,y,z\in2I$ and $[u,v]=uv-vu$. Then $A(x,y,z)=0$ and
\begin{align*}
A(x\ell,y,z)&=(x[\overline y,\overline z])\ell, & A(x\ell,y\ell,z)&=[z,\overline yx],\\
A(x,y\ell,z)&=(y[x,\overline z])\ell, & A(x\ell,y,z\ell)&=[\overline y,\overline zx],\\
A(x,y,z\ell)&=(z[x,y])\ell, & A(x,y\ell,z\ell)&=[x,\overline zy],\\
A(x\ell,y\ell,z\ell)&=(y[\overline yx,\overline yz])\ell.
\end{align*}
\end{lem}
\begin{proof}
From \eqref{eq:G0} we have $x(b\ell)=(bx)\ell$, $(b\ell)z=(b\overline z)\ell$ and $(a\ell)(b\ell)=-\overline ba$. For the last identity,
\[
((x\ell)(y\ell))(z\ell)=-(z\overline yx)\ell,\qquad (x\ell)((y\ell)(z\ell))=-(x\overline yz)\ell,
\]
hence the associator is $(x\overline yz-z\overline yx)\ell$. Since $y\overline y=1$ this is $(y(\overline yx\,\overline yz-\overline yz\,\overline yx))\ell$. The other identities are proved in the same way.
\end{proof}

\begin{thm}\label{thm:ass}
For each of the seven classes that are not contained in $\I$, and for every $\alpha\in\Zp$, the number of triples with $N(A(x,y,z))=\alpha$ is $120\,C(\alpha)$, where $C(\alpha)$ is the number of pairs $(u,v)$ in $2I$ with
\begin{equation}\label{eq:trace}
2-\tr(uvu^{-1}v^{-1})=\alpha .
\end{equation}
The values are given in Table~\ref{tab:comm}. In particular $2\,635\,200$ of the $240^3$ triples of units of $\G$ associate, i.e., the fraction $61/320$.
\end{thm}

\begin{table}[h]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{lccccccccc}
\toprule
$\alpha$&$0$&$2-\varphi$&$1$&$3-\varphi$&$2$&$1+\varphi$&$3$&$2+\varphi$&$4$\\\midrule
trace of $g$&$2$&$\varphi$&$1$&$\varphi-1$&$0$&$1-\varphi$&$-1$&$-\varphi$&$-2$\\
order of $g$&$1$&$10$&$6$&$5$&$4$&$10$&$3$&$5$&$2$\\
size of the class&$1$&$12$&$20$&$12$&$30$&$12$&$20$&$12$&$1$\\
$\sum_\chi\chi(g)/\chi(1)$&$9$&$\frac53$&$\frac95$&$\frac12$&$\frac8{15}$&$\frac53$&$\frac3{10}$&$\frac12$&$1$\\[2pt]
$C(\alpha)$&$1080$&$2400$&$4320$&$720$&$1920$&$2400$&$720$&$720$&$120$\\
$120\,C(\alpha)$&$129600$&$288000$&$518400$&$86400$&$230400$&$288000$&$86400$&$86400$&$14400$\\
\bottomrule
\end{tabular}
\vspace{2mm}
\caption{\emph{The commutators $g$ of the binary icosahedral group and the associators of the double. The last row is the number of triples with associator of norm $\alpha$ in each of the seven classes.}}\label{tab:comm}
\end{table}

\begin{proof}
The norm is multiplicative and the units have norm one, thus by Lemma~\ref{lem:comm} the norm of the associator is $N([u,v])$ for a pair $(u,v)$ that depends on the class, e.g., $(\overline yx,\overline yz)$ for the last one. In each case the map $(x,y,z)\mapsto(u,v)$ is surjective from $(2I)^3$ to $(2I)^2$ and its fibres have $120$ elements. Moreover, $N(uv-vu)=N(uv(vu)^{-1}-1)=2-\tr(uvu^{-1}v^{-1})$, where $\tr$ is twice the real part. By a theorem of Frobenius \cite{Se}, in a finite group $\Gamma$ the number of pairs $(u,v)$ with $uvu^{-1}v^{-1}=g$ is $|\Gamma|\sum_\chi\chi(g)/\chi(1)$, where the sum is over the irreducible characters. In $2I$ the trace separates the nine conjugacy classes, so that $C(\alpha)$ is $120$ times the size of the class times this sum. The characters of $2I$ have degrees $1,2,2,3,3,4,4,5,6$ and give the values in the table. For $\alpha=0$ we find $120\cdot9$. The triples that associate are $120^3+7\cdot129600=2\,635\,200$.
\end{proof}

The class of the triples contained in the second half $\I\ell$ deserves a comment. This half is not a subalgebra, and it is as far from associativity as the mixed classes. For instance $A(i\ell,\ell,j\ell)=(ij-ji)\ell=2k\ell$, which has norm $4$.

\subsection*{Comparison with the integral octonions of Coxeter}
There is another natural octonionic order over $\Zp$, i.e., the extension $\Cox\otimes\Zp$ of the order $\Cox$ of the integral octonions of Coxeter. Its norm is also unimodular, and in fact these two orders are the only ones with this property and with a definite norm, up to isomorphism \cite{Cor18}. They have the same number of units of norm one.

\begin{prop}\label{prop:cox}
The elements of norm one in $\Cox\otimes\Zp$ are the $240$ units of $\Cox$, i.e., the roots of $E_8$. In particular $\G$ and $\Cox\otimes\Zp$ are not isomorphic.
\end{prop}
\begin{proof}
Let $u,v\in\Cox$. Since $\varphi^2=\varphi+1$, we have
\[
N(u+\varphi v)=\bigl(N(u)+N(v)\bigr)+\varphi\bigl(B(u,v)+N(v)\bigr).
\]
If this is $1$, then $N(u)+N(v)=1$ and one of $u,v$ is zero. For $u=0$ the coefficient of $\varphi$ is $N(v)=1$, which is not possible, hence $v=0$ and $N(u)=1$. The root systems $H_4\oplus H_4$ and $E_8$ are different, e.g., the first is decomposable.
\end{proof}

Thus the irreducible system of $240$ units over the golden ring exists, but it is the old $E_8$ and not a new system of golden type. The difference between the two orders is also visible in the multiplication. An enumeration of the triples of units of $\Cox$ gives
\begin{equation}\label{eq:coxass}
\begin{array}{c|ccccc}
N(A)&0&1&2&3&4\\\hline
\text{triples}&1353024&7644672&4064256&677376&84672
\end{array}
\end{equation}
so that about $9.8\%$ of the triples associate, against the $19.1\%$ of $\G$. In this precise sense the double of the icosians is closer to an associative ring than the integral octonions of Coxeter, as one can expect from the presence of the large associative subring $\I$.

\section{A consequence for quasicrystals}\label{sec:quasi}
The icosians are used in the theory of quasicrystals \cite{MP,BG}. The passage from the lattice in dimension $8$ to a set of points in dimension $4$ uses the two real embeddings of $\Q(\s)$. We denote by $x\mapsto x'$ the conjugation $\varphi\mapsto1-\varphi$ applied to the coordinates of an icosian. If $W\subset\R^4$ is a compact set with nonempty interior and boundary of measure zero, the set of points
\begin{equation}\label{eq:model}
\Lambda(W)=\{x\in\I:x'\in W\}\subset\R^4
\end{equation}
is a model set. It satisfies $\varphi\Lambda(W)=\Lambda(\varphi'W)$, which is the algebraic form of the inflation. Its diffraction consists of sharp peaks, whose positions belong to the projection of the dual of the lattice $\{(x,x'):x\in\I\}$ \cite{BG}.

Here one could suspect that the determinant $625$ plays a role. With the trace form the dual lattice is five times finer in four directions, while with the form $E$ the lattice is $E_8$ and coincides with its dual, thus one could think that the two descriptions predict different peaks. This is not the case.

\begin{prop}\label{prop:peaks}
Let $\Lambda(W)$ be as in \eqref{eq:model}. The peaks of its diffraction lie in $\frac2{\s}\,\I$, in the convention in which the phases are $e^{-2\pi i\,k\cdot x}$, and this module is the same if it is computed with the trace lattice or with its $E_8$ version.
\end{prop}
\begin{proof}
The scalar product of $\R^4$ is $x\cdot y=\frac12B(x,y)$. The dual of $\{(x,x')\}$ with respect to $x\cdot k+x'\cdot k^\ast$ is made of the pairs with $k^\ast=k'$ and $\frac12\Tr B(x,k)\in\Z$ for all $x$, and by Proposition~\ref{prop:forms} this means that $k\in2L^\#=\frac2{\s}\I$. In the $E_8$ version one uses the scalar product $x\cdot(\lambda y)+x'\cdot(\lambda'y')$ with $\lambda=\varphi/\s$, i.e., the same lattice after a different rescaling of the physical and of the internal space. The dual for this product is $2\I$. The corresponding wave vector is $\lambda y$ with $y\in2\I$, and it runs over $\frac{2\varphi}{\s}\I=\frac2{\s}\I$, because $\varphi$ is a unit.
\end{proof}

Therefore the discriminant of the lattice is a property of the scalar product that we put on the pair of spaces, and it cannot be observed in the positions of the peaks. What can be observed is the module, and the module is the same.

\section{Verification}\label{sec:check}
All the numerical statements of this work have been checked with a program in exact integer arithmetic, provided as an ancillary file, which uses pairs of integers for the elements of $\Zp$. It builds the group $2I$ from the basis \eqref{eq:basis}; it computes the determinants of the two forms \eqref{eq:two}; it enumerates the $13321$ icosians with $\Tr N(x)\leq8$ and compares their number for each value of the norm with \eqref{eq:mw}; it checks the identity \eqref{eq:sigma} for $m\leq40$; it finds the twelve isotropic planes of $\I/\s\I$ and their stability; it checks that the left multiplications of $\G/\s\G$ generate an algebra of dimension $64$; and it enumerates all the $240^3$ triples of units, for $\G$ and for the order of Coxeter, directly from the multiplication and without Lemma~\ref{lem:comm}. The values \eqref{eq:R} and \eqref{eq:coxass} are obtained in this way, whereas the other statements have the proofs given above.

\section{Conclusions and Future Developments}\label{sec:conc}
In this work we compared the icosians with their octonionic double. The two orders share the same good property over the golden ring, i.e., a unimodular norm, but they differ as soon as one looks at the rational integers. The trace lattice of the icosians is contained in exactly twelve copies of $E_8$, which are the left and the right ideals of $M_2(\F_5)$ and correspond, for each side, to the six axes of order five of the icosahedron. The trace lattice of the double is contained in $39312$ even unimodular lattices, and no one of them respects the multiplication. In our opinion this is a clear example of how the loss of associativity makes an algebra more rigid: the ideals disappear, and with them all the enlargements.

We have also seen that the non-associativity of the double is governed by an associative object. The associators of its units are commutators of the binary icosahedral group, and their distribution is given by the characters of this group. The same method applies to the double of any order whose units form a finite group, for instance to the Hurwitz integers.

Some questions remain open. The first one concerns the $39312$ unimodular lattices of rank $16$. Each of them is isometric to $E_8\oplus E_8$ or to the other even unimodular lattice of the same rank, and it would be interesting to know how many there are of each kind and how the automorphisms of $\G$ permute them. A second question is whether the distribution \eqref{eq:coxass} for the units of Coxeter has an explanation similar to that of Theorem~\ref{thm:ass}, although these units form a Moufang loop and not a group. Finally, the exceptional Lie algebras that arise from $\G$ are studied in \cite{Cor18}, and it is natural to ask which part of the icosahedral geometry described here survives in them.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}